\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.15in,textheight=9in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\input{glyphtounicode}
\definecolor{ink}{RGB}{22,55,81}
\definecolor{link}{RGB}{13,77,113}
\newcommand*{\Contributor}{Erdit Hoxha}
\newcommand*{\Affiliation}{}
\newcommand*{\ContributorORCID}{0009-0002-3463-0775}
\newcommand{\PaperTitle}{A sharp 86-test threshold for Benjamini--Hochberg in a one-factor Gaussian model}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={\PaperTitle},pdfauthor={\Contributor},
 pdfsubject={Multiple testing and false discovery rate control},
 pdfkeywords={Benjamini-Hochberg, two-sided tests, Gaussian dependence, interval arithmetic}}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\FDR}{\operatorname{FDR}}
\newcommand{\FDP}{\operatorname{FDP}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\HW}{\mathcal H}
\newcommand{\lo}[1]{\underline{#1}}
\newcommand{\hi}[1]{\overline{#1}}
\newcommand{\dif}{\,\mathrm{d}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\PaperTitle\par}
\ifx\Contributor\empty\else
 \medskip{\large\Contributor\par}
 \ifx\Affiliation\empty\else{\small\Affiliation\par}\fi
 \ifx\ContributorORCID\empty\else
  {\small\href{https://orcid.org/\ContributorORCID}{https://orcid.org/\ContributorORCID}\par}
 \fi
\fi
\medskip
{\small 16 December 2026}
\end{center}

\begin{abstract}
We determine the smallest number of tests for which the
Benjamini--Hochberg procedure can exceed its target false discovery
rate in a one-factor model at level $q=0.001$. The $K-1$ true nulls
are two-sided Gaussian tests with common loading $b\in[0,1)$.
Conditional on the factor, the single signal is independent of the
nulls. Its $p$-value is at most $q/K$ when the factor is positive.
Meng certified failure at $K=86$ and reported numerical evidence for
control through $85$. We prove that the false discovery rate divided by
$q$ is strictly below $0.99995$ for every $K\leq85$ and every allowed
loading. Thus the threshold is exactly $86$. The proof retains signed
differences between adjacent ranks in Meng's half-window bound and uses
a separate count argument near perfect dependence. An integer-arithmetic
certificate covers the continuous parameter range. We also prove an
endpoint characterization of the worst independent signal under a
unimodality condition on the conditional null bin probabilities.
\end{abstract}

\noindent\small\textbf{Keywords.} Multiple testing, false discovery rate,
Gaussian dependence, interval arithmetic.\\
\textbf{MSC 2020.} Primary 62J15. Secondary 62F03, 65G20.
\normalsize

\section{The failure dimension}\label{sec:intro}

The Benjamini--Hochberg procedure (BH) controls the false discovery rate
under independence \cite{BH} and under certain forms of positive
dependence \cite{BY}. Even positive correlations between the underlying
Gaussian statistics can permit failure for two-sided tests. Dobriban
\cite{Dobriban} established asymptotic failure and also gave an
$85$-test example with \emph{two} signals at level $10^{-4}$. Here we
consider \emph{one} signal at level $10^{-3}$. Meng \cite{Meng} gave
a certified example in this setting and asked for a matching lower
bound on the number of tests. The
gap is small. At level $0.001$ the numerical upper bound reported by
Meng \cite[Table~3]{Meng} is $0.999926$ times the target at $85$ tests,
and a certified example exceeds the target at $86$. A proof must cover an
entire interval of correlations and every smaller dimension.

\subsection{Model and main result}

Let $K\geq2$, $m=K-1$, and let $Y,\varepsilon_1,\ldots,\varepsilon_m$
be independent standard normal variables. Write $\phi$ for the standard
normal density and $Q$ for its upper tail. For $0<q<1$ put
\begin{equation}\label{eq:model}
 X_i=bY+s\varepsilon_i,\quad s=\sqrt{1-b^2},\quad
 p_i=2Q(|X_i|),\quad t_j=jq/K,\quad c_j=Q^{-1}(t_j/2).
\end{equation}
Here $0\leq b<1$, $1\leq i\leq m$ indexes the true nulls, and
$1\leq j\leq K$ indexes the thresholds. The alternative $p_K$ is
independent of the \emph{vector} $(p_1,\ldots,p_m)$ given $Y$. It
satisfies $p_K\leq t_1$ almost surely on $\{Y>0\}$. Its conditional law
on $\{Y<0\}$ is arbitrary. This is the class $\cA$ of
\cite[Section~3.3]{Meng}, with the independence assumption made explicit.

Let $R=\max(\{0\}\cup\{j:p_{(j)}\leq t_j\})$. BH rejects the $R$ smallest
$p$-values. With $V$ the number of rejected true nulls, let
$\FDP=V/(R\vee1)$ and $\FDR=\EE[\FDP]$. Write $K^*(q,\cA)$ for the
smallest dimension for which some member of this class has $\FDR>q$.
At $K=1$ there are no true nulls.

\begin{thm}\label{thm:main}
For $q=1/1000$ and $2\leq K\leq85$, every member of $\cA$ satisfies
\begin{equation}\label{eq:main}
  \frac{\FDR}{q}<\frac{19999}{20000}=0.99995 .
\end{equation}
At $K=86$, with $b=39/89$ and $p_K=2Q(|621/100+Y|)$,
\[
  1.00004424657 < \frac{\FDR}{q} < 1.00004441701 .
\]
Consequently $K^*(1/1000,\cA)=86$. The same threshold holds if the
signal is restricted to $p_K=2Q(|\mu+Y|)$ with $\mu\geq c_1$.
\end{thm}

The upper bound on the dimension was already proved by Meng
\cite[Theorem~1 and Table~C.1, example F]{Meng}. The missing direction,
posed in \cite[Section~6, problem~1]{Meng}, is the uniform inequality
through $85$. We prove it for the stronger half-window upper bound of
\cite[Proposition~6]{Meng}. Our rational example at $86$ makes both
directions reproducible from a single certificate. The restriction on
the positive half of the factor distribution matters. The theorem
makes no assertion about arbitrary covariance matrices, unrestricted
Gaussian means, or other target levels. For related results with
different quantifiers, see Meng \cite{MengFour} for four tests near
$q=0.05$ and \cite{MengSmall} for small levels with alternatives
allowed to depend on the observed nulls.

\paragraph{Proof strategy.}
A conditional leave-one-out calculation confines the rejection count to
a random interval. A deterministic counting identity caps the resulting
maximum at the level of each realized sample. This handles the nearly
singular regime. Away from it we subtract an exactly integrable term
and bound the remaining signed differences using two adjacent counts.
The certificate checks these inequalities on overlapping loading ranges.
Section~\ref{sec:endpoint} gives an exact optimization over conditional
signal laws. It also shows that the half-window bound is strictly
conservative when $K\geq3$ and $0<b<1$. This analytic result is
independent of the numerical proof.

\section{A conditional bound and its exact cap}\label{sec:window}

Write $y=|Y|$. Conditional on either sign at magnitude $y$, the null
$p$-values are independent with the same distribution. Define
\begin{equation}\label{eq:F}
 F_j=Q\left(\frac{c_j-by}{s}\right)+Q\left(\frac{c_j+by}{s}\right),
 \qquad h_j=\frac{F_j}{j},\qquad w(y)=2\phi(y).
\end{equation}
Thus $F_j$ is the conditional probability of a null $p$-value at most
$t_j$, and $w$ is the density of $|Y|$. We include equality whenever
we say a value is below a threshold. We suppress $(b,y)$ and use
conditional expectations and probabilities until integrating over $y$.

\subsection{The rejection interval}

Set null $i$ to zero and denote the resulting rejection count by $R_i$.
Restoring $p_i$ rejects it exactly when $p_i\leq t_{R_i}$, in which
case $R=R_i$. Indeed, the crossing at $R_i$ then persists, and increasing
a value cannot create a later crossing. Conversely, lowering an already
rejected value to zero leaves the counts at and above the original
crossing unchanged. Conditional independence gives the contribution
$\EE[h_{R_i}]$ of null $i$ to the conditional expected FDP, at a fixed
signed factor value. This is the leave-one-out calculation used in
\cite{Lei,Meng}.

With this null still set to zero, let $L_i$ and $U_i$ be the totals when
the signal is set to $1$ and $0$, respectively. Dropping the index $i$,
write $N'_j$ for the number among the other $n=K-2$ nulls at most $t_j$.
Then
\begin{equation}\label{eq:LU}
 \begin{split}
 L&=1+\max\{0\leq a\leq n:N'_{a+1}\geq a\},\\
 U&=2+\max\{0\leq a\leq n:N'_{a+2}\geq a\}.
 \end{split}
\end{equation}
The maxima are over integers. Monotonicity gives $L_i\leq R_i\leq U_i$.
On $Y>0$, $R_i=U_i$ because a signal below the first threshold acts
like a zero. Put
\begin{align}
 g_0&=m\EE[h_U],\qquad g_1=m\EE[h_L],\qquad
 W=m\EE\!\left[\max_{L\leq j\leq U}h_j\right], \label{eq:W}\\
 H&=\tfrac12(g_0+W),\qquad
 \HW_K(b)=\frac1q\int_0^\infty w(y)H(y)\dif y. \label{eq:HW}
\end{align}
Here $g_0$ and $g_1$ are the conditional expected FDPs for a signal equal
to $0$ and $1$, respectively. Averaging the two signs gives
$\FDR/q\leq\HW_K(b)$. Meng's half-window bound
\cite[Proposition~6]{Meng} uses $\min(W,1)$ in place of $W$.
Lemma~\ref{lem:clip} shows that the cap is automatic.

\subsection{Two consequences of unimodality}

A finite sequence is called unimodal if it is nondecreasing up to some
index and nonincreasing thereafter. This includes monotone and constant
sequences.

\begin{lem}\label{lem:shape}
For the null law in \eqref{eq:F}, both $(F_j-F_{j-1})_{j=1}^K$, with
$F_0=0$, and $(h_j)_{j=1}^K$ are unimodal.
\end{lem}

\begin{proof}
The change of variable $z=Q^{-1}(t/2)$ gives the conditional density
\[
 f(t)=\frac1s\exp\left(-\frac{b^2(z^2+y^2)}{2s^2}\right)
                   \cosh\left(\frac{byz}{s^2}\right),\qquad 0<t<1.
\]
As a function of $z$, its logarithmic derivative divided by $z$ is
\[
 -\frac{b^2}{s^2}+\left(\frac{by}{s^2}\right)^2\frac{\tanh u}{u},
 \qquad u=byz/s^2 ,
\]
with the continuous value at zero. This expression is nonincreasing
because $\tanh(u)/u$ decreases for $u>0$. Hence the density has at most
one peak. Reversing the order of the parameter preserves unimodality.

For $a=q/K$ the sliding integral $\int_x^{x+a}f(t)\dif t$ has derivative
$f(x+a)-f(x)$. This is nonnegative before the interval reaches a mode,
nonincreasing while it straddles the mode, and nonpositive afterwards.
Sampling at $x=(j-1)a$ proves the first assertion. The second sequence
consists of the successive averages of the first. Such averages increase
through the rising part. Once a new term falls below the preceding
average, every subsequent term is at most the new average, inductively.
This proves the second assertion.
\end{proof}

To control $W$, return to all $m$ original nulls. Write $N_j$ for their
count at or below $t_j$. Let $A$ be the BH count with signal $1$ and
$S$ that with signal $0$. Then $A<S$. Indeed $S\geq1$ and every crossing
at a positive rank with signal $1$ gives a crossing one rank later with
signal $0$. Also $N_S=S-1$, since an extra null would force a later
crossing.

\begin{lem}[A samplewise identity]\label{lem:clip}
Choose any mode $d$ of $h_j$ and put $C_i=\min(U_i,\max(L_i,d))$. Then
$W=\EE[Z_d]$, where
\begin{equation}\label{eq:clip}
 Z_d=\sum_{i=1}^m\frac{\ind\{p_i\leq t_{C_i}\}}{C_i}
 =\begin{cases}
  1& d\leq A,\\
  N_d/d & A<d<S,\\
  (S-1)/S & d\geq S.
 \end{cases}
\end{equation}
In particular $0\leq Z_d\leq\ind\{S\geq2\}$, $W\leq1$, and
$H\leq 1-1/(2K)$.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:shape}, $h_{C_i}$ is the maximum in the corresponding
interval. Since $C_i$ is conditionally independent of $p_i$, summing its
expected contribution gives $W$. The rest of the claim concerns a
fixed sample. For each $i$, $L_i\geq A$ and $U_i\geq S$.

If $d\leq A$, then $C_i=L_i$ for every $i$. The leave-one-out identity
with signal $1$ gives a total contribution of one, since $A>0$ and all
rejections are nulls. If $d\geq S$, then $C_i\geq S$. A contributor
satisfies $p_i\leq t_{U_i}$, so the same identity with signal $0$ gives
$U_i=S$ and hence $C_i=S$. All $S-1$ nulls below $t_S$ contribute.

Finally, if $A<d<S$, then $C_i=\max(L_i,d)$. A contributor with $C_i>d$
would give $A=L_i>d$, a contradiction. Every $p_i\leq t_d$ contributes,
so the sum is $N_d/d$, strictly below one by $A<d$. At $S=1$ only the
last case of \eqref{eq:clip} applies. The bound on $H$ now follows from
$g_0=\EE[(S-1)/S]\leq1-1/K$.
\end{proof}

\begin{prop}[Limit at perfect dependence]\label{prop:limit}
For each fixed $K\geq2$ and $0<q<1$,
\[
 \lim_{b\uparrow1}\HW_K(b)=1-\frac{1}{2K}-\frac{1}{2K^2}.
\]
\end{prop}
\begin{proof}
Fix $y$ for which $p=2Q(y)$ differs from all $t_j$. Conditional null
bin indicators converge almost surely to the indicators for the common
value $p$, and $F_j$ converges to $\ind\{p\leq t_j\}$. In this limit
$g_0=(m/K)\ind\{p\leq q\}$. If $p\leq t_m$, then $L=m$, $U=K$ and
$W=1$. If $t_m<p\leq q$, only $h_K$ is positive and $U=K$, giving
$W=m/K$. For $p>q$ we have $W=0$. These limits follow by taking finite
maxima and bounded conditional expectations. With $y=|Y|$, $p$ is
uniform on $[0,1]$. Dominated convergence using Lemma~\ref{lem:clip}
gives $\int wW\to q(1-1/K^2)$ and $\int wg_0\to qm/K$. Averaging proves
the formula.
\end{proof}

\section{Bounds uniform in the loading}\label{sec:uniform}

We now set $q=1/1000$. There are two estimates. The first avoids
differentiating in $b$ near $1$. The second exploits cancellation to
resolve the smaller margin at intermediate loadings.

\subsection{A bound from the last crossing}\label{sec:near}

\begin{prop}\label{prop:high}
With the convention that a zeroth power is one even when its base
involves an unused threshold,
\begin{align}
 J_1 &=
 \frac{m}{4}\big(F_2+\max\{F_2,2F_1\}\big)(1-F_3)^{m-1}, \nonumber\\
 J_r &=
 \binom{m}{r}\left(1-\frac{1}{2(r+1)}\right)
 F_{r+1}^{\,r}(1-F_{r+2})^{m-r}\qquad (2\leq r\leq m),\nonumber\\
 H &\leq\min\left\{1-\frac{1}{2K},\ \sum_{r=1}^{m}J_r\right\}.
 \label{eq:high}
\end{align}
\end{prop}

\begin{proof}
By Lemma~\ref{lem:clip}, $H$ is the expectation of
$\big((S-1)/S+Z_d\big)/2$. The integrand vanishes on $S=1$.
On $S=r+1$, exactly $r$ nulls are at most $t_{r+1}$. Every remaining
null exceeds $t_{r+2}$ since otherwise a later crossing occurs. Thus
\begin{equation}\label{eq:cross}
 \PP(S=r+1)\leq\binom{m}{r}F_{r+1}^{\,r}(1-F_{r+2})^{m-r}.
\end{equation}
For $r\geq2$ insert $Z_d\leq1$. For $S=2$, conditional on the label of
the sole null below $t_2$, its law is the null law truncated at $t_2$.
Avoidance of later crossings restricts only the other observations.
If $d=1$, \eqref{eq:clip} indicates whether this null lies below $t_1$,
with conditional mean $F_1/F_2$. If $d\geq2$, $Z_d=1/2$. Combining
$\max(F_1/F_2,1/2)$ with \eqref{eq:cross} gives $J_1$.
Lemma~\ref{lem:clip} supplies the other bound in \eqref{eq:high}.
\end{proof}

\subsection{A signed decomposition}\label{sec:signed}

Write $x^+=\max(x,0)$ and $x^-=\max(-x,0)$. For $1\leq k<K$ put
\[
 D_k=w(h_k-h_{k+1}),\qquad A_k=\PP(U>k),\qquad B_k=\PP(L>k).
\]
Here $A_1=1$ and $B_k\leq A_k$. Define
\begin{equation}\label{eq:E}
 E=\tfrac12 D_1^+(1-B_1)
    +\sum_{k=2}^{K-1}
       \left(D_k^- A_k-\tfrac12 D_k^+(A_k+B_k)\right).
\end{equation}

\begin{lem}\label{lem:decomp}
We have $wH=m(wh_2+E)$, and therefore
\begin{equation}\label{eq:int}
 \HW_K(b)\leq \frac{m}{K}+1000m\int_0^8 E(b,y)\dif y+2^{-38}.
\end{equation}
\end{lem}

\begin{proof}
By unimodality, every positive drop on an interval occurs after a
maximum on that interval. Hence
\[
 w\max_{L\leq j\leq U}h_j
 = wh_U+\sum_{k=1}^{K-1}D_k^+\ind\{L\leq k<U\}.
\]
Also $U\geq2$, so $wh_U=wh_2-\sum_{k=2}^{K-1}D_k\ind\{U>k\}$.
Taking expectations gives \eqref{eq:E}. Each null $p$-value is uniform
before conditioning. Hence $\int_0^\infty wh_2\dif y=q/K$ for every
$b$. On $[0,8]$ extend only the nonnegative baseline $wh_2$ to the
half-line. On the remaining tail use $H\leq1$ and
$2000Q(8)\leq250\phi(8)<2^{-38}$. Here and below
$Q(x)\leq\phi(x)/x$ follows by bounding $1$ by $u/x$ in the defining
integral for $u\geq x>0$. Section~\ref{sec:norm} verifies the last
numerical comparison.
\end{proof}

\subsection{Enclosing the event probabilities}\label{sec:counts}

In a rectangle of $(b,y)$ values let underlines and overlines denote
valid lower and upper bounds throughout. Fix a retained rank
$1\leq r\leq K-1$. For $0\leq p\leq u\leq1$ let $X_v$ count the
members of a common sample of $n=K-2$ independent uniforms below $v$.
For $0\leq j\leq n$ define
\begin{align}
 T(j;p,u)
 &=\PP(X_p\geq j\ \text{or}\ X_u\geq j+1) \nonumber\\
 &=\PP\{\Bin(n,u)\geq j+1\}+\binom{n}{j}p^j(1-u)^{n-j}.
 \label{eq:two}
\end{align}
Set $T=0$ for $j>n$. The second term is the event that exactly $j$
observations are below $u$ and all of them are below $p$.

For $k\leq r$, use
$u=\lo F_{\min(k+2,K)}$ and $p=\min(\lo F_{k+1},u)$. From
\eqref{eq:LU} we may take
\begin{equation}\label{eq:lows}
 \lo A_k=T(k-1;p,u),\qquad \lo B_k=T(k;p,u).
\end{equation}
These events retain only crossings at totals $k+1,k+2$ and increase
with both probabilities. At $k=K-1$ the second crossing is impossible.

For the upper bounds start at
$\hi A_{r+1}=\PP\{\Bin(n,\hi F_K)\geq r\}$.
The event $U>r+1$ requires at least $r$ nulls at or below $t_K$ among
the $n$ under consideration. Recursing downwards for $k=r,\ldots,2$,
take
\begin{equation}\label{eq:ups}
 \hi A_k=\min\left\{1,\hi A_{k+1}+
               \binom{n}{k-1}\hi F_{k+1}^{\,k-1}\right\}.
\end{equation}
The added term bounds $\PP(U=k+1)$ by a union over subsets of $k-1$
nulls below $t_{k+1}$.

If $r<K-1$, omit the negative contributions after $r$ and use
\begin{equation}\label{eq:remaining}
 \sum_{k=r+1}^{K-1}D_k^- A_k
 \leq \hi A_{r+1}\sum_{k=r+1}^{K-1}D_k^-
 \leq \hi A_{r+1}\frac{\hi w\,\hi F_K}{r+1}.
\end{equation}
The total increase on a suffix of a nonnegative unimodal sequence is at
most its maximum there, and $h_j\leq F_K/(r+1)$ on this suffix.
If both lower endpoints in \eqref{eq:lines} are positive for $D_r$,
then $h_r>h_{r+1}$ throughout. The suffix is nonincreasing, so we use zero.

\subsection{Integrating the signed terms}\label{sec:chords}

Consider a rectangle with centre $(b_0,y_0)$ and half-widths $a_b,a_y$.
For each $D_k$, enclose its central value in $[d_l,d_u]$ and its
derivatives on the rectangle by
$|\partial_bD_k|\leq M_b$ and $\partial_yD_k\in[v_l,v_u]$. Writing
$x=(c_j-by)/s$ and $z=(c_j+by)/s$, one obtains
\begin{align}
 \partial_y F_j&=\frac b s\{\phi(x)-\phi(z)\},\qquad w'=-yw,\nonumber\\
 \partial_b F_j&=\frac{(y-bc_j)\phi(x)-(y+bc_j)\phi(z)}{s^3}.
 \label{eq:derivatives}
\end{align}
The definition of $D_k$ and interval operations now give all derivative
bounds.

For fixed $b$, put $t=y-y_0$. Applying the mean value theorem first in
$b$ and then in $y$ gives a lower bound
$d_l-a_bM_b+\min(v_lt,v_ut)$ and an upper bound
$d_u+a_bM_b+\max(v_lt,v_ut)$. The lower bound is concave in $t$, the
upper bound convex. Their chords therefore bound $D_k$ from below and
above. With $e=a_bM_b$, the chord endpoints are
\begin{equation}\label{eq:lines}
 \begin{array}{c|cc}
     &t=-a_y & t=a_y\\ \hline
 \text{lower}&d_l-e-a_yv_u & d_l-e+a_yv_l\\
 \text{upper}&d_u+e-a_yv_l & d_u+e+a_yv_u .
 \end{array}
\end{equation}

For $k=1$ apply $(1-\lo B_1)x^+/2$ to the upper line. For $k\geq2$ apply
\begin{equation}\label{eq:convex}
 x\longmapsto
   \max\{-\hi A_k x,-(\lo A_k+\lo B_k)x/2\}
\end{equation}
to the lower line. The first function is increasing and the second is
decreasing, with weak inequalities allowed. As
$0\leq(\lo A_k+\lo B_k)/2\leq\hi A_k$, these substitutions bound the
corresponding terms of \eqref{eq:E} from above for both signs. Each
function is convex. Its composition with an affine function lies below
the chord joining its endpoint values. Thus the panel length times
their arithmetic mean bounds the integral, even if $D_k$ changes sign
inside the panel. We add the constant bound in \eqref{eq:remaining}
when needed.

\section{The finite certificate}\label{sec:certificate}

\begin{prop}[Uniform upper bounds]\label{prop:certificate}
For each integer $2\leq K\leq85$, the normalized half-window bound
satisfies
\begin{equation}\label{eq:cert}
 \begin{array}{ll}
 \HW_K(b)<19999/20000 & \text{if }0\leq b\leq205/256,\\
 \HW_K(b)\leq0.9961592737 & \text{if }4/5\leq b<1 .
 \end{array}
\end{equation}
\end{prop}

The proof is a finite calculation with integers and rational fractions.
We specify the parameter cover, the rounding rules and the bounds
checked by the accompanying programs. Section~\ref{sec:replay} gives
the command for reproducing every comparison. Since $205/256>4/5$,
the two ranges cover all allowed loadings.

\subsection{Partition and test in the interior}\label{sec:partition}

For each $K$, a partition of $[0,205/256]$ is given in
\code{anc/cover.csv}. Each row specifies $K$, the two endpoints multiplied
by $D=2^{54}$, the retained rank $r$, and a panel count $N$. The loading
intervals are obtained by bisection. At depth $\ell$, use
$N=128\cdot2^{\lfloor\ell/2\rfloor}$ equal panels on $[0,8]$. For upper
loading endpoint $\beta$ take
\[
 r=\min\{K-1,r_0\},\qquad
 r_0=\begin{cases}
    6&\beta\leq5/8,\\
    10&5/8<\beta\leq47/64,\\
    18&47/64<\beta.
 \end{cases}
\]
The partition was found by bisecting intervals on which the target
bound was unresolved in a preliminary calculation. The file contains
only subdivision data. The verifier checks the width and alignment of
every interval, both outer endpoints, equality of adjacent endpoints,
all integer dimensions, $r$ and $N$. It recomputes the bounds from
scratch. No monotonicity in $K$ or $b$ is used.

On each rectangle the program \code{interior.py} computes the bounds in
Sections~\ref{sec:counts} and~\ref{sec:chords}. Let $u_i/D$ be its upper
bound on the \emph{mean} of $E$ over panel $i$, valid for every loading
in the current interval. By \eqref{eq:int}, an integer numerator for the
upper bound with denominator $D$ is
\begin{equation}\label{eq:round}
 C=\left\lceil\frac{m(DN+8000K\sum_{i=1}^{N}u_i)}{KN}\right\rceil
       +2^{54-38}.
\end{equation}
The test is $20000C<19999D$ on every row. Table~\ref{tab:cover}
gives the size of this calculation.

\begin{table}[htbp]
 \centering\small
 \caption{Subdivision of the interior by dimension. Each panel is a
 rectangle in the loading and factor magnitude.}\label{tab:cover}
 \begin{tabular}{@{}lrrr@{}}
 \toprule
 Dimensions $K$ & Loading intervals & Panels & Greatest depth\\
 \midrule
 $2$--$40$  & $1\,104$ & $732\,672$ & 6\\
 $41$--$70$ & $1\,681$ & $1\,546\,752$ & 7\\
 $71$--$80$ & $898$ & $1\,071\,104$ & 8\\
 $81$--$84$ & $523$ & $883\,200$ & 10\\
 $85$ & $291$ & $1\,399\,808$ & 13\\
 \midrule
 Total & $4\,497$ & $5\,633\,536$ & 13\\
 \bottomrule
 \end{tabular}
\end{table}

Interval endpoints have denominator $D$. Lower endpoints round down
and upper endpoints round up. For a product one takes the extrema of
the four endpoint products before rounding. Integer square roots bound
$s$ at the two loading endpoints and reciprocals reverse their order.
For \eqref{eq:two} the binomial sums are evaluated exactly with
denominator $D^n$ before rounding to scale $D$. In detail, for the
integer $u_0=Du$ use $P_0=1$ and
\[
 P_i=(D-u_0)P_{i-1}+\binom ni u_0^i .
\]
Then $P_j(D-u_0)^{n-j}$ is the numerator of
$\PP\{\Bin(n,u)\leq j\}$. Subtracting
$\binom nj (Dp)^j(D-u_0)^{n-j}$ before taking the complement gives
\eqref{eq:two}. The same recurrence gives $\hi A_{r+1}$.

\subsection{Normal enclosures in the interior}\label{sec:norm}

The file \code{normal.py} constructs all normal data. It first works at
scale $P=2^{256}$. Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$, with $64$ and $65$ terms of the
alternating series, brackets $\pi$. Integer square roots then enclose
$\phi(0)$, and $Q(0)=1/2$. Let $a_i$ and $b_i$ denote the Taylor
coefficients of $\phi$ and $Q$ about a real point $x$, with $a_{-1}=0$.
The identities $\phi'=-x\phi$ and $Q'=-\phi$ give
\begin{equation}\label{eq:taylor}
 a_{i+1}=-\frac{xa_i+a_{i-1}}{i+1},\qquad b_{i+1}=-\frac{a_i}{i+1}.
\end{equation}
On the complex unit circle about any real point,
$|\phi|\leq e^{1/2}/\sqrt{2\pi}<1$. Cauchy's estimate therefore bounds
all $|a_i|$ by one. The second recurrence gives the same bound for
$|b_i|$, $i\geq1$. At distance at most $1/G$, $G>1$, the error after
degree $d$ is at most
\begin{equation}\label{eq:geometric}
 \sum_{i=d+1}^{\infty}G^{-i}=\frac{1}{(G-1)G^d}.
\end{equation}

With $G=16$ and $d=64$ this is less than $1/P$. Using interval Horner
evaluation with an extra unit on each side, the program advances in
steps of $1/16$ from $0$ to $11$. It verifies
$250\phi(8)<2^{-38}$ and $\phi(11)<2^{-85}$. It brackets each $c_j$
needed by the calculation by bisection in $[3,5]$ down to width $1/D$,
comparing $Q$ with $j/(2000K)$ by cross multiplication. An inconclusive
comparison stops verification.

To evaluate many intervals quickly, the program starts a second
Taylor expansion at each required multiple of $1/2048$ using the
degree-$64$ enclosures and \eqref{eq:taylor}. It retains degrees zero
through four. For each coefficient the chosen integer divided by $D$ is
checked to be within $2/D$ of the entire coefficient interval.
Each Horner multiplication rounds down with error less than $1/D$.
Writing $G=2048$, the propagated errors in units of $1/D$, including
\eqref{eq:geometric}, total less than
\[
 \frac{2+1}{1-1/G}+1<5,\qquad
 \frac{D}{(G-1)G^4}<1 .
\]
Thus padding by five units in each direction suffices. At $x\geq11$
zero with the same padding encloses both functions by the tail bound.
Symmetry handles negative arguments. The range of $Q$ on an interval
uses its endpoints, while that of $\phi$ also includes the maximum at
zero when present.

\subsection{Loadings close to one}\label{sec:highcalc}

The program \code{boundary.py} integrates \eqref{eq:high}. The loading
endpoints, in units of $1/1000$, are
\[
 800,805,810,815,820,830,840,850,860,870,880,900,920,940,960,980,990,1000.
\]
The final interval excludes $1$. The strips in $y$ are $[0,1]$ followed
by intervals of length $1/100$ up to $5$, or up to $3.29$ on the final
loading interval. For the rest of the half-line use $1-1/(2K)$ times
its probability.

Let $[a,d]$ be a loading interval with the endpoint convention above,
$[l,u]$ a magnitude strip, and $[x,z]$ an enclosure of $c_j$. To bound
the first tail of \eqref{eq:F} from above minimize
\[
 f(v)=\frac{x-vu}{\sqrt{1-v^2}},\qquad
 f'(v)=\frac{vx-u}{(1-v^2)^{3/2}}
\]
over the loading interval. Clip $u/x$ to the interval. At an interior
minimum $f(v)=\sqrt{x^2-u^2}$. If the clipped value is $1$, use the
trivial upper probability one. A lower bound for this tail uses the
maximum with $z,l$ replacing $x,u$, attained at one of the endpoints
when $d<1$. Use zero for the lower probability when $d=1$. The other
tail lies between zero and $Q(x/\sqrt{1-a^2})$. This avoids any
division by zero. Use upper bounds for the positive powers of $F_j$
and lower bounds for $F_j$ in complements in \eqref{eq:high}. The cap
can be applied as soon as the partial sum reaches it.

Here the normal integrals use a separate mesh $1/B=10^{-4}$. The
initial density is bracketed as above with $16$ and $17$ terms. The
density ratio between mesh points $i$ and $i+1$ is
$\exp(-(2i+1)/(2B^2))$. Its initial value and constant multiplier
$\exp(-1/B^2)$ are bracketed by the cubic and quadratic sums for
$\exp(-x)$. Densities and ratios round outwards at scale $2^{80}$.
The monotone right and left rectangle sums up to $10$, together with
$0\leq Q(10)\leq\phi(10)/10$, bound the normal tails. Tail probabilities
round outwards at scale $2^{36}$. Direct cross multiplication checks the
resulting quantile brackets, and integer square roots round standardized
distances outwards. Strip mass bounds are differences of the \emph{same}
cumulative upper rectangle sums, so each difference retains exactly
the upper rectangles on that strip.

\paragraph{Outcome.}
The largest $C/D$ in \eqref{eq:round} was
$281460891651447/281474976710656$, at $K=84$. The largest boundary
bound over the $17\cdot84=1428$ cases, rounded up to ten decimal places,
was $0.9961592737$, at $K=85$ and $0.99\leq b<1$. These are upper
bounds for adaptively chosen intervals. Their locations need not
maximize the actual FDR. This completes the calculation for
Proposition~\ref{prop:certificate}.

\section{Two adjacent dimensions with the same parameters}\label{sec:example}

For $K=85$ and $86$ take
\begin{equation}\label{eq:example}
 X_i=\frac{39Y+80\varepsilon_i}{89}\quad(1\leq i<K),\qquad
 X_K=\mu+Y,\qquad \mu=621/100.
\end{equation}
All $p$-values are two-sided. The identity $39^2+80^2=89^2$ gives unit
variances. The coefficient matrix of the independent normals is
invertible, so the covariance is positive definite. Since $\mu>c_1$,
the example belongs to $\cA$. These parameters are close to those of
Meng's example F \cite[Table~C.1]{Meng}. Keeping the coefficients fixed
makes the change at one additional true null explicit.

\begin{table}[htbp]
 \centering\small
 \caption{Rational-parameter examples from \eqref{eq:example}. Both
 endpoints in each row are strict bounds on $\FDR/q$.}\label{tab:pair}
 \begin{tabular}{@{}crrrr@{}}
 \toprule
 $K$ & Panels & Node evaluations & Lower bound & Upper bound\\
 \midrule
 85 & 160 & $2\,720$ & $0.99992198402$ & $0.99992215159$\\
 86 & 161 & $2\,737$ & $1.00004424657$ & $1.00004441701$\\
 \bottomrule
 \end{tabular}
\end{table}

\subsection{Condition on the signal bin}\label{sec:recursion}

In this section $y$ denotes the \emph{signed} value of $Y$. Let $j$ be
the first rank at which $p_K\leq t_j$, with $j=K+1$ if there is none.
For a fixed bin $j$ let $p^0_{(i)}$ denote the ordered null $p$-values
and put
\[
 e_i=\ind\{j\leq i+1\},\qquad s_i=t_{i+e_i},\qquad
 f_i=\PP(p_1\leq s_i\mid Y=y),\quad 1\leq i\leq m.
\]
The number of rejected nulls equals the last crossing index of
$p^0_{(i)}\leq s_i$, or zero if there is none. Indeed, such a crossing
gives at least $i$ rejected nulls. For $e_i=1$ there are at least
$i+1$ rejections in total. For $e_i=0$ the first $i$ nulls are already
below $t_i$. Conversely, if exactly $i>0$ nulls are rejected, the
total is $i$ or $i+1$. In the latter case $j\leq i+1$ and in either
case $p^0_{(i)}\leq s_i$. The total must equal $i+e_i$, since for
$e_i=1$ a total of $i$ would force a further crossing.

Let $G_r$ be the probability that $m-r$ fresh nulls have no crossing
at thresholds $s_{r+1},\ldots,s_m$. Partition by the last crossing.
If it is at index $i>r$, exactly $i-r$ observations lie below $s_i$,
and the rest avoid all subsequent crossings. The latter avoidance
already forces those observations above $s_i$. This gives
\begin{align}
 G_m&=1,\qquad
 G_r=1-\sum_{i=r+1}^m\binom{m-r}{i-r}f_i^{\,i-r}G_i ,
 \label{eq:rec}\\
 \gamma_j(y)&=\sum_{i=1}^{m}\binom mi f_i^iG_i
                          \left(1-\frac{e_i}{i+1}\right), \label{eq:gamma}
\end{align}
where $\gamma_j$ is the conditional expected FDP for bin $j$.
Equation~\eqref{eq:rec} is the usual Bolshev recursion after reflection
of uniform order statistics \cite{vonSchroeder}. Exact calculations
based on order statistics for multiple testing are also developed
in \cite{RV}.

\subsection{Certified integration}\label{sec:quad}

Since $-c_K<\mu-8<c_K$ and $\mu>c_1$, the only signal transitions
on $[-8,8]$ are at $c_K-\mu,\ldots,c_1-\mu$. Use the lower brackets
of the $c_j$ from Section~\ref{sec:norm} to split this interval. Dealing
with shifted cuts costs at most $K/D$ in absolute FDR, because both
the density and the change of conditional payoff are bounded by one.
On each resulting interval of length $L$, use
$1+\lfloor5L\rfloor$ equal panels of half-width $h\leq1/10$. Each
panel uses its own fixed-bin function at both endpoints, which removes
any ambiguity at the shared cuts.

For fixed $j$, the function $\phi(z)\gamma_j(z)$ is entire. Integrate
the measurable FDP for bin $j$, a bounded function of the $m$ real
null statistics, against the product of their normal densities with
means $bz$ and variances $s^2$. For $z=u+iv$ the absolute value of
each density at a real observation is its value for mean $bu$ times
$\exp(b^2v^2/(2s^2))$. On compact sets a Gaussian majorant permits
analytic continuation under the integral. For $|v|\leq1$ the result is
\begin{equation}\label{eq:complex}
 |\phi(z)\gamma_j(z)|\leq
 \frac{1}{\sqrt{2\pi}}\exp\left(\frac{1+mb^2/s^2}{2}\right)
 < M_*:=\frac{3^{11}}2 ,
\end{equation}
since $b/s=39/80$ and $m\leq85$.

Map $[-1,1]$ affinely to each panel. The nodes are zero and both signs
of each component of the vector
\[
 (195,383,556,707,831,924,981,1000)/1000 .
\]
The program \code{witness.py} integrates the Lagrange basis to obtain
the weights. It verifies positivity and exactness on all monomials
through degree $16$ by rational arithmetic. Cauchy's estimate on the
unit disk about the centre bounds the Taylor remainder by
$M_*h^{17}/(1-h)$. Both integration and the positive quadrature have
norm $2h$ on that panel. Their difference therefore contributes at most
$4hM_*h^{17}/(1-h)$ per panel.

At each node use the degree-$64$ enclosures of Section~\ref{sec:norm}
and round to denominator $D$. The density argument moves by at most
$1/D$. Each standardized tail argument moves by at most
$(1+89/80)/D<3/D$ from rounding the cut and the argument. The
derivatives of $\phi$ and $Q$ have magnitude at most one on the real
line. The program also checks that each final lookup is within $2/D$
of its enclosure. Thus the density error is at most $3/D$ and the
error on each $f_i$ at most $10/D$.

The rounded $f_i$ are checked to be nondecreasing and in $[0,1]$.
For these values \eqref{eq:rec} is exact with denominator $D^{m-r}$
for $G_r$, and \eqref{eq:gamma} is exact with common denominator
$D^m\operatorname{lcm}(1,\ldots,K)$. Couple the true and rounded bin
labels using the same $m$ independent uniforms. For each null a change
requires its uniform to fall in one of $m$ intervals of length at most
$10/D$. The union bound gives $10m^2/D$ for any label to change.
Since the FDP lies in $[0,1]$, the total allowance for rounding,
including the cuts and positive weights of total mass $16$, is
\[
 \frac{K+16(3+10m^2)}{D}.
\]
After including the integration error and the omitted tail in
$[0,2Q(8)]$, multiplication by $1000$ gives Table~\ref{tab:pair}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Equations~\eqref{eq:W}--\eqref{eq:HW} and
Proposition~\ref{prop:certificate} prove \eqref{eq:main} in every
dimension below $86$ with a true null. The second row of
Table~\ref{tab:pair} proves failure at $86$ within the stated Gaussian
subclass. Both conclusions follow.
\end{proof}

\section{The exact worst conditional signal}\label{sec:endpoint}

The half-window bound lets the rank vary with the other nulls. An
independent signal cannot generally realize that choice. We now identify
the actual optimum. The argument requires no computation and applies at
every level $0<q<1$.

Fix a conditional law in which the $m=K-1$ null $p$-values are
independent and identically distributed, with
$0<F_1<\cdots<F_K<1$ at the BH thresholds. Set $F_0=0$ and
$\delta_i=F_i-F_{i-1}$. Retain the notation $A,S,g_0,g_1$ from
Section~\ref{sec:window}. Equivalently we may draw uniform nulls,
replace $t_i$ by $F_i$ and preserve the signal's first crossing bin.
When $F_i/i$ is monotone, the interval argument already identifies
the worse endpoint, in agreement
with Benjamini and Yekutieli \cite[Theorem~5.3]{BY}. For related
least favorable configurations see Roquain and Villers \cite{RV}.
We consider the case where the ratios may first rise and then fall.

\begin{thm}[Endpoint optimality]\label{thm:end}
If $(\delta_i)_{i=1}^K$ is unimodal, the largest expected FDP over
all laws of a single signal independent of the null vector equals
$\max\{g_0,g_1\}$. It is attained by a signal $p$-value that is
identically zero or identically one.
\end{thm}

\subsection{A decomposition by the active rejection count}

Let $\eta_r=\PP(A=0\mid S=r)$. All conditioning events have positive
probability by the strict inequalities for $F_j$. If the signal first
reaches the thresholds at rank $j$, then on $S=r$ two cases are
possible. For $j\leq r$ the crossing at $r$ persists and the FDP is
$(r-1)/r$. For $j>r$ no crossing can involve the signal, so the FDP
equals $\ind\{A>0\}$. Relative to a signal fixed at one, the gain in
expected FDP is therefore
\begin{equation}\label{eq:gain}
 \sum_{r=j}^{K}\PP(S=r)\big(\eta_r-1/r\big).
\end{equation}
The empty sum corresponds to $j=K+1$. An independent randomized signal
forms a convex combination of these gains.

Conditional on $S=r$ and the labels of the $r-1$ nulls below $t_r$,
these lower observations are independent draws truncated at $t_r$.
Indeed all later crossing restrictions concern the remaining observations.
For $A=0$, the $i$th smallest of the lower observations must exceed
$t_i$ for each $i<r$. No rank at or above $r$ can cross with the signal
absent. To represent the lower bin labels we can use independent uniforms
on $[0,F_r]$ with boundaries $F_1,\ldots,F_{r-1}$, even for discrete
null laws. Define ordered volumes by
\begin{equation}\label{eq:vol}
 V_1(x)=1,\qquad V_{k+1}(x)=\int_{F_k}^x V_k(u)\dif u
       \quad(x\geq F_k).
\end{equation}
Fixing the largest order statistic in the integral gives
\begin{equation}\label{eq:eta}
 \eta_r=\frac{(r-1)!\,V_r(F_r)}{F_r^{\,r-1}},\qquad \eta_1=1 .
\end{equation}

\subsection{A comparison for ordered volumes}

For auxiliary boundaries $F_i^*=a+id$, $a\geq0$, $d>0$, denote the
corresponding volumes and probabilities by asterisks. Direct induction
in \eqref{eq:vol} gives, for $k\geq2$ and $x\geq a+(k-1)d$,
\begin{equation}\label{eq:affine}
 V_k^*(x)=\frac{(x-a)^{k-2}(x-a-(k-1)d)}{(k-1)!},
 \qquad \eta_k^*=\frac1k\left(1+\frac{a}{kd}\right)^{-(k-1)}.
\end{equation}
The case $a=0$ is the equal-spacing calculation behind the independent
Simes identity \cite{Simes}. Auxiliary endpoints may exceed one, since
\eqref{eq:eta} normalizes by the full length of the uniform interval.

\begin{lem}\label{lem:ratio}
Let $k\geq2$. If $F_i\leq F_i^*$ for $1\leq i<k$, then the
ratio $V_k(x)/V_k^*(x)$ is
nonincreasing on $x>F_{k-1}^*$.
\end{lem}
\begin{proof}
Start with the constant ratio for $k=1$, with no lower boundary.
At the step from $i$ to $i+1$ split the numerator integral at $F_i^*$.
The portion from $F_i$ to $F_i^*$ is a nonnegative constant divided
by the increasing denominator $V_{i+1}^*(x)$. The other portion, after
division, is the weighted mean of $V_i/V_i^*$ on $[F_i^*,x]$ with
weight $V_i^*$. By induction the integrand ratio is nonincreasing, so
this mean cannot increase as $x$ increases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:end}]
We prove that once $\eta_r<1/r$, all later inequalities are strict in
the same direction. Suppose $2\leq r<K$ and $\eta_r<1/r$. Set
$d=\delta_r$. Necessarily $d<F_r/r$. Otherwise, by unimodality,
$\delta_i-F_r/r$ for $1\leq i\leq r$ has a nonpositive initial part
followed by a nonnegative part. Its sum is zero. Hence
$F_i\leq iF_r/r$ for $i<r$. Decreasing the lower boundaries can only
increase the no-crossing probability. Equation~\eqref{eq:affine} with
$a=0$ and step $F_r/r$ would give $\eta_r\geq1/r$.

Thus $a=F_r-rd>0$. Some earlier increment exceeds $d$, so
$\delta_{r+1}\leq d$. The negative entries of $\delta_i-d$ through
index $r$ can occur only in an initial segment. Every partial sum is
at most the total $a$, which implies
\[
 F_i\leq a+id=F_i^*\quad (1\leq i\leq r),\qquad F_r=F_r^*.
\]
Increasing the upper endpoint $F_{r+1}$ to $F_r+d$ with the lower
boundaries fixed increases the no-crossing probability weakly, by
scaling all uniforms by the same factor. Lemma~\ref{lem:ratio} and
$F_r=F_r^*$ give
\[
 \frac{\eta_{r+1}}{\eta_{r+1}^*}
 \leq\frac{V_{r+1}(F_r+d)}{V_{r+1}^*(F_r+d)}
 \leq\frac{V_r(F_r)}{V_r^*(F_r)}
 =\frac{\eta_r}{\eta_r^*}.
\]
The middle inequality averages the nonincreasing ratio $V_r/V_r^*$
over $[F_r,F_r+d]$. Substituting \eqref{eq:affine} yields
\[
 \eta_{r+1}<\frac1{r+1}\,
 \frac{(1+a/(rd))^{r-1}}{(1+a/((r+1)d))^r}
 <\frac1{r+1}.
\]
The second inequality follows since $(x-1)\log(1+c/x)$ is strictly
increasing for $x\geq1$ and $c>0$, by $\log(1+u)>u/(1+u)$ for $u>0$.

The summands of \eqref{eq:gain} are consequently nonnegative up to a
rank and strictly negative thereafter, allowing an empty negative part.
Every suffix sum is bounded by the larger of the full sum and zero.
These are the gains at $j=1$ and $j=K+1$, which proves the theorem.
\end{proof}

The conclusion extends to zero bin masses by mixing in weight
$\epsilon>0$ of the uniform law over all $K+1$ bins, including the bin
above $q$. This preserves unimodality of the first $K$ masses. Fixed-bin
expected FDPs are polynomials in the masses, so let $\epsilon\downarrow0$.

\begin{cor}\label{cor:exact}
For the Gaussian nulls of \eqref{eq:model} at fixed $K,b,q$,
\begin{equation}\label{eq:opt}
 \sup_{\text{admissible signal laws}}\FDR
 =\int_0^\infty\phi(y)\big(g_0(y)+\max\{g_0(y),g_1(y)\}\big)\dif y .
\end{equation}
At a fixed magnitude $y$, the window value $W$ equals the larger
endpoint value if and only if $(h_i)$ is monotone in either direction.
\end{cor}
\begin{proof}
Lemma~\ref{lem:shape} permits Theorem~\ref{thm:end} at each signed
factor value. On the positive side the choice is already fixed in its
effect. On the negative side choose the endpoint with larger expected
FDP. This is a measurable choice because both expectations are finite
sums in the bin probabilities. It attains \eqref{eq:opt}. Any value
in $(0,t_1]$ can replace zero. An optimizing conditional signal need
not have a Gaussian representation.

For a monotone sequence the window maximum is always attained at the
same endpoint. Conversely, for each $1\leq k<K$, there is positive
probability that $k-1$ of the $n$ other nulls fall below $t_1$ and the
rest exceed $t_K$. On this event $L=k$ and $U=k+1$. A strict rise in
$h$ therefore implies $W>g_1$, and a strict drop implies $W>g_0$.
\end{proof}

\begin{cor}[Strictness of the half-window bound]\label{cor:strict}
If $K\geq3$, $0<b<1$ and $0<q<1$, then
\[
 \sup_{\text{admissible signal laws}}\frac{\FDR}{q}<\HW_K(b).
\]
Equality holds if $b=0$ or $K=2$. Both sides have the limit in
Proposition~\ref{prop:limit} as $b\uparrow1$.
\end{cor}
\begin{proof}
At $y=0$ and $b>0$ the conditional density in Lemma~\ref{lem:shape}
is strictly increasing in $t$, so $h_1<h_2$. As $y\to\infty$,
$F_1,F_2\to1$ and $h_1>h_2$ eventually. Let $y_0$ be the first
positive $y$ with $h_1=h_2$. At this point
$\delta_1=\delta_2$. In fact $\delta_3<\delta_2$. To see this, the
density is strictly monotone on either side of its mode, allowing an
endpoint mode, by the strict decrease of $\tanh(u)/u$ for $u>0$.
The derivative of the sliding integral in Lemma~\ref{lem:shape} is
strictly positive before the mode enters the interval, strictly
decreasing while the interval straddles it, and strictly negative
afterwards. Equal integrals over the first two bins therefore place
the maximum of the sliding integral strictly between their starting
points. This proves the strict drop at the third bin.

Thus $h_2>h_3$ at $y_0$, and by continuity $h_1<h_2>h_3$ on an open
interval just to its left. Corollary~\ref{cor:exact} gives a strictly
positive gap on this interval. For $b=0$ all ratios coincide, and for
$K=2$ any two ratios are monotone. Finally, with the notation of
Proposition~\ref{prop:limit}, $g_1\to\ind\{p\leq t_m\}$ away from the
thresholds. The limiting maximum of $g_0$ and $g_1$ is precisely the
limiting $W$ found there. Apply dominated convergence in \eqref{eq:opt}.
\end{proof}

\begin{rem}[Failure without the shape assumption]
For $K=3$ let $(F_1,F_2,F_3)=(1/5,1/4,4/5)$. The increments first
decrease and then increase. In the four successive signal bins,
\eqref{eq:rec}--\eqref{eq:gamma} give the expected FDPs
\[
 143/300,\qquad 143/300,\qquad 38/75,\qquad 29/80.
\]
The third bin strictly improves on both endpoints.
\end{rem}

\section{Reproducibility and scope}\label{sec:replay}

From the directory containing \code{main.tex} and \code{anc/}, run
\begin{center}
\code{python3 anc/check.py -{}-jobs 3}
\end{center}
The checks used CPython 3.12.3 on Linux. They require Python 3.10 or
later and only the standard library. Omitting the jobs option selects a
single process. The parameter cover is the only input data. The file
\code{anc/verification.log} collects results from separate component
runs for comparison. The verifier never reads this file. A combined
run adds a final status line after the component results.

\begin{table}[htbp]
 \centering\small
 \caption{Checks selected by appending \code{-{}-part} and the indicated
 name to the command. The first four support the numerical proof.}
 \label{tab:replay}
 \begin{tabular}{@{}lp{4.63in}@{}}
 \toprule
 Name & Scope\\
 \midrule
 \code{cover} & Validate the $4\,497$ loading intervals and panel counts.\\
 \code{interior} & Recompute \eqref{eq:round} over the full partition.
 Append \code{-{}-dimension 85} to restrict this part to one dimension.\\
 \code{boundary} & Check \eqref{eq:high} on the $1\,428$ dimension and loading pairs.\\
 \code{witness} & Enclose the FDR in both rows of Table~\ref{tab:pair}.\\
 \code{finite} & Test the identities on small samples by exact enumeration.\\
 \code{audit} & Check the normal tables by an independent series calculation.\\
 \bottomrule
 \end{tabular}
\end{table}

The supplementary finite checks enumerate all $8\,787$ sorted null
bin profiles for $2\leq K\leq8$. They compare the samplewise identity
and last-crossing reduction with direct BH counts, and compare
\eqref{eq:gamma} with enumeration for several rational laws. A separate
count verifies the sign implication in Theorem~\ref{thm:end} on
$4\,348$ unimodal vectors of integer bin masses in $\{1,2,3,4\}$ over
the same dimensions.

The normal audit starts from
$\pi/4=\arctan(1/2)+\arctan(1/3)$ and separately encloses the
Maclaurin series of the exponential and its integral at each point.
It bounds the alternating remainders once the terms decrease. For
the Taylor coefficients it expands
$\phi(x+t)=\phi(x)\exp(-xt)\exp(-t^2/2)$ directly. This checks
$3\,740$ critical-value brackets for $K=2,\ldots,86$, all $225\,280$
fine-grid coefficients, and $100\,001$ boundary tail enclosures.

\paragraph{Scope.}
The threshold concerns existence of a violation in $\cA$. The
absolute excess in the $86$-test example is only about
$4.43\cdot10^{-8}$. The exact optimization in \eqref{eq:opt} can
serve as a starting point at other levels, where the window bound
may lose enough to change the candidate integer threshold. Determining
the first failure for general Gaussian covariance is a separate problem.

\paragraph{Computational tools and provenance.}
Erdit Hoxha selected the problem and requested a parallel search for
a proof. OpenAI Codex, including parallel agents, developed the
arguments, implemented the calculations, ran the checks and drafted
the manuscript. The mathematical
reductions and their translation into executable code remain subject
to independent review.

\end{document}